\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
\fi

\usepackage{tikz}
\definecolor{deep}{RGB}{18,78,95}
\definecolor{accent}{RGB}{0,116,105}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Reconstructing linear codes from projections}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={One-Sided Cost Limits for Reconstructing Linear Codes from Coordinate Projections},
  pdfkeywords={linear codes, puncturing, partition-crossing hypergraphs, linear programming, reconstruction}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\Q}{\mathbb Q}

\newcommand{\cW}{\mathcal W}

\newcommand{\mumin}{\mu_{n,L}}

\begin{document}
\title{One-Sided Cost Limits for Reconstructing\\ Linear Codes from Coordinate Projections}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A query returns the projection of an unknown linear code onto a prescribed
set of coordinates. How many queries, fixed in advance, separate every
pair of admissible codes in at least $\delta$ answers? We fix the dimension
$k$, the query size $b\ge k+2$ and a field of order greater than two.
A length-$n$ candidate must have support at least $k+L$, where
$L\to\infty$ and $L=o(n)$. We measure cost by the mean number of queries
containing a $(k+1)$-set. When $\delta/L\to\lambda>0$, the minimum
cost lies asymptotically between the one-sided values of a single
monotone function. At every
positive rational $\lambda$ we give two finite linear programs computing
these values exactly. At an integer $t$ the left value is $t+1$ and the
right value is strictly larger unless $t=1$ and $b=k+2$.
Even at the same distance $tL+1$, the two values occur on opposite sides
of the logarithmic scale. The proof combines a partition criterion,
integer allocations on incidence trees and a sparse hypergraph matching.
\end{abstract}


\section{Introduction}

Consider an unknown line in $\F_3^n$. We are allowed to inspect any three
coordinates at a time. Each answer is the entire projected subspace, and
the list of triples must be fixed before any answers arrive. Suppose the
line has at least $1+L$ nonzero coordinates and we want any two lines to
disagree on at least $2L+1$ calls. How many triples do we need?

In units of $\binom n2/3$, the answer tends to $3$ for
$L=\lfloor\sqrt{\log n}\rfloor$ and to $16/5$ for $L=\lfloor\sqrt n\rfloor$.
The required distance is just one above $2L$ in both examples.
The obstruction to the smaller cost comes from cycles in the
link graphs of the triples (Section~\ref{sec:partitions}).
We determine the two limiting values and give a finite test for a
jump of the cost curve at any positive rational ratio.

\subsection{Model and normalization}

Fix a prime power $q>2$ and integers $k\ge1$, $b\ge k+2$.
Let $n,L,\delta$ be positive integers with $n\ge b$ and $L\le n-k$. The candidates are all
$k$-dimensional linear subspaces $X\le\F_q^n$ whose support has size
at least $k+L$. A coordinate belongs to the support if it is nonzero
on some word of $X$. Thus at most $n-k-L$ columns of a generator matrix
may vanish. Coordinates are labeled.

A call on a \emph{window} $W\in\binom{[n]}b$ returns
$X|_W=\{x|_W:x\in X\}$. A list $\cW=(W_1,\ldots,W_F)$ may have
repetitions, counted separately. Let $F_\delta(n,L)$ denote the least
length of a list satisfying
\begin{equation}\label{eq:dist}
  \#\{j:X|_{W_j}\ne Y|_{W_j}\}\ge\delta
  \quad\text{for every distinct pair of candidates }X,Y .
\end{equation}
This is the usual Hamming distance criterion. To correct $e$ arbitrary
answer substitutions and $f$ marked erasures one takes $\delta=2e+f+1$.
Indeed, erasing up to $f$ disagreements and splitting the remaining
ones between two records proves necessity. The triangle inequality
on the unerased calls proves sufficiency.

Throughout, put
\[
 r=k+1,\quad s=b-k,\quad B=n-k,\quad
 C=\binom br,\quad N=\binom nr,\qquad
 \mumin(\delta)=\frac{C F_\delta(n,L)}{N}.
\]
Call an $r$-set a \emph{face} and a $k$-set a \emph{core}. Each call
contains $C$ faces, so $\mumin$ is the minimum mean number of calls
per face. We take limits along sequences with
\begin{equation}\label{eq:scale}
 n\to\infty,\qquad L\to\infty,\qquad L=o(n).
\end{equation}

\subsection{Main results}

\begin{theorem}[One-sided limits]\label{thm:main}
There is a nondecreasing right-continuous function $\Phi=\Phi_{k,b}$
on $(0,\infty)$, independent of $q>2$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under \eqref{eq:scale}, if $\delta/L\to\lambda>0$, then
\begin{equation}\label{eq:main}
 \Phi(\lambda-)\le\liminf\mumin(\delta)
 \le\limsup\mumin(\delta)\le\Phi(\lambda).
\end{equation}
On any prescribed sequence of $n,L$ satisfying \eqref{eq:scale},
one can choose distances with $\delta/L\to\lambda$ that attain
the lower endpoint as a limit, and others that attain the upper endpoint.
\item At every positive rational $u=p/h$ in lowest terms, the two
finite rational linear programs in Section~\ref{sec:program} give
\begin{equation}\label{eq:both}
 \Phi(u-)=P^-(u),\qquad \Phi(u)=P^+(u).
\end{equation}
Their sizes depend only on $k,b,p,h$. In addition,
\[
 0\le\Phi(u+\theta)-\Phi(u)=O_{k,b,p,h}(\theta^{1/h})
 \qquad(\theta\downarrow0).
\]
\item For rational $u>0$ and $L=o(\log n)$,
$\mumin(\lceil uL\rceil)\to\Phi(u-)$.
\end{enumerate}
\end{theorem}

In particular, the limit at every continuity point is independent of
the growth rate of $L$. There are at most countably many exceptional
ratios. Attainability allows the distances to vary. It does not imply
two different limits for one fixed rounding rule. At a rational ratio, equality of the two optima decides continuity.
For example, when $k=1$ and $b=3$, the values at $5/2$ are
$15/4$ and $72/19$, a gap of $3/76$ (Section~\ref{sec:cert}).
The programs need not be small. We do not know whether all discontinuities
are rational.

\begin{theorem}[Integer jumps]\label{thm:integer}
For every integer $t\ge1$, let $m=t+1$. Then
\begin{equation}\label{eq:integer}
 \Phi(t-)=m,\qquad
 \Phi(t)=\frac{m(m+1)}{m+A_m/C},
\end{equation}
where $A_m$ is the optimum of the smaller program \eqref{eq:rootLP}.
The jump is strict except when $t=1$ and $s=2$.
As $\theta\downarrow0$,
$\Phi(t+\theta)-\Phi(t)=\Theta_{k,b,t}(\theta)$.
Under \eqref{eq:scale} we have
\begin{equation}\label{eq:offset}
 \begin{aligned}
  \mumin(tL+1)&\longrightarrow \Phi(t-) &&\text{if } L=o(\log n),\\
  \mumin(tL+j)&\longrightarrow \Phi(t) &&\text{if }\log n=o(L),\quad
                                  1\le j=o(L).
 \end{aligned}
\end{equation}
\end{theorem}

In \eqref{eq:offset} the second assertion requires a positive offset.
The one-sided values alone do not specify the cost at $\delta=tL$
for an arbitrary growth rate. The full transition for $L$ comparable to $\log n$ remains open here.
For the first jump at $1/s$, the threshold is always
$\lceil L/s\rceil$. One extra unit of distance changes the leading
cost on \emph{every} scale in \eqref{eq:scale}
(Proposition~\ref{prop:first}).

\subsection{Context and proof strategy}

Maynard and Siemons \cite{ms} ask when a collection of punctures
or residuals determines a linear code up to isomorphism. We retain
all coordinate labels and optimize the number of projections of a
fixed size, with a distance requirement on the answer records.
Pimentel-Alarc\'on, Boston and Nowak \cite{pnb} study identifiability
of a generic real subspace from coordinate projections. Here a single
list must separate every pair in a finite-field class, including
subspaces with many vanishing coordinates. The related problem of
describing a prescribed fiber of the projection map \cite{fibers}
starts with specified answers. In \eqref{eq:dist} all possible
answers enter the design criterion.

Bujt\'as and Tuza \cite{bt} study families of sets crossing every
partition of a fixed ground set. A related use in orbit reconstruction appears in \cite[Section~4]{orbit}. Our criterion in
Section~\ref{sec:partitions} imposes a multiplicity on partitions of
\emph{every} $(k+L)$-set. Calls may also use coordinates outside that
set. The first jump is governed by an ordinary covering number
\cite{cover}. At one core the neighborhood inequalities are related
to the Hall conditions for combinatorial batch codes and their erasure
versions \cite{batch,jung}. There is also an exact local analogy with
fractional repetition codes. If $s=2$ and the link is a simple
$m$-regular graph on external points with calls as edges, a girth
greater than $L$ guarantees at least $(m-1)L+1$ edges meeting any
$L$ points \cite[Lemma~12]{se}. Our lists allow varying degrees,
and one window simultaneously contributes to the links of all its
cores. We have to realize the local allocations jointly.

Our two programs describe how much capacity each call reserves for
each incident face. Recursive allocations on trees also occur in the
analysis of capacitated matchings by Leconte, Lelarge and Massouli\'e
\cite{llm}. We derive finite inequalities from a worst-case expansion
condition by unfolding bounded neighborhoods. A second set of messages
detects incidences where the first inequalities are tight. Controlling
cycles of these incidences is what distinguishes the right limit.

Section~\ref{sec:extract} proves necessity of the programs. For
sufficiency, Section~\ref{sec:real} uses the hypergraph edge-coloring
theorem of Pippenger and Spencer \cite{ps,gcs} to realize local patterns
on a common coordinate set. Section~\ref{sec:transfer} derives the limits.
Sections~\ref{sec:integer} and~\ref{sec:examples} give the integer
formula, the logarithmic comparison and explicit examples.

\section{Partitions and neighborhoods}\label{sec:partitions}

A window \emph{crosses} a partition if it meets every class.
All classes are required to be nonempty.

\begin{proposition}\label{prop:partition}
The minimum distance of the list in \eqref{eq:dist} is the minimum
number of crossing calls over the partitions of $(k+L)$-subsets of
$[n]$ into $r$ classes.
\end{proposition}
\begin{proof}
Given distinct candidates $X,Y$, put $E=X+Y$. Its dimension is
at least $r$ and at least $k+L$ coordinate forms are nonzero on
$E$. Choose an ordered basis of $E^*$ from the coordinate forms.
Retain $k+L$ nonzero positions, including the first $r$ basis positions.
For each retained form let $i$ be its last nonzero coefficient index
in this basis and give it color $\min(i,r)$. Every color occurs.
One form of each color gives $r$ independent forms by their distinct
last indices. A crossing call therefore has $\dim(E|_W)\ge r$.
If $X|_W=Y|_W$, their sum has dimension at most $k$, a contradiction.

Conversely, take a partition and two hyperplanes in $\F_q^r$ with
normals $(1,\ldots,1)$ and $(a,1,\ldots,1)$ where $a\notin\{0,1\}$.
Copy the $i$th coordinate to every position of class $i$ and put
zeros outside the partitioned set. The two images have dimension $k$
and support size $k+L$. Both hyperplanes project onto any proper
subset of their coordinates. Thus the images disagree precisely on
the crossing windows.
\end{proof}

For $n\ge b$ there are always enough windows to complete any face.
Every partition has at least $L$ transversals, obtained by varying
one representative at a time from a base transversal. Assigning
$\lceil\delta/L\rceil$ fresh calls to each face gives
\begin{equation}\label{eq:cheap}
             \mumin(\delta)\le C\lceil\delta/L\rceil .
\end{equation}
\lead{Why the field matters}
Only the construction of the two normals used $q>2$. Over $\F_2$ take
$k=1$, $n=5$, $b=3$ and $L=2$. The two windows $\{1,2,3\}$ and
$\{3,4,5\}$ determine every line. The unique nonzero word is recovered
from its restrictions, using a zero vector on any window with zero
projection. Yet neither window crosses $\{\{1\},\{4,5\}\}$.

\lead{The link at a core}
Fix a core $A$. Its link is the bipartite incidence graph between the
$B$ external points $x\notin A$ and the labels of calls containing $A$.
Each call has $s$ external points. Write $I_A(U)$ for the set of labels
incident to at least one member of $U$. For a face $R=A\cup\{x\}$,
its degree $d(R)$ is $|I_A(\{x\})|$, independent of the chosen core.
The repetition loss is
\begin{equation}\label{eq:loss}
 D_A(U)=\sum_{x\in U}d(A\cup\{x\})-|I_A(U)|
       =\sum_{e:A\subset W_e} (|U\cap W_e|-1)_+ .
\end{equation}
The partitions consisting of $k$ singleton classes and one remaining
class impose
\begin{equation}\label{eq:star}
 |I_A(U)|\ge\delta\quad\text{for every } A,\ |U|=L .
\end{equation}
The next lemma explains why inequalities within links suffice in the
constructions. A mark on a face applies at all of its cores.

\begin{lemma}[Completion]\label{lem:complete}
Suppose an initial list has maximum face degree at most a constant $D$.
For every core suppose $|I_A(U)|\ge v|U|$ on sets of at most $L$
unmarked points, where $v>0$ is fixed. Append $\lceil v\rceil$ fresh
calls per marked face, each containing it. For large $L$, every
partition has at least $\lceil vL\rceil$ crossing calls. If the initial
bound is $v|U|+1$ for nonempty $U$, appending $\lceil v\rceil+1$
calls per mark guarantees $\lceil vL\rceil+1$.
\end{lemma}

\begin{proof}
In \eqref{eq:star}, count the initial calls only on the unmarked
points and the new labels only on the marked points. In the strengthened
version either a nonempty unmarked set or one marked point supplies
the extra unit. For any other partition, choose a base
transversal $R=\{a_1,\ldots,a_r\}$ with $a_i$ in class $P_i$.
The base and all single replacements give $L$ faces. Group them by
the class replaced, assigning the base to one group. Each group has
a common core. Calls meeting two groups, in the sense of containing
one face from each, contain $R$. There are at most $D$ such labels, each counted at most $r$ times.
Thus the overlap loss is at most $(r-1)D$.

Choose a largest class $P_j$, a different nonsingleton class $P_i$
and $y\in P_i\setminus\{a_i\}$. Add a disjoint group of
$|P_j|-1$ transversals by replacing $a_i$ by $y$ and $a_j$ by
each alternative in $P_j$. A call counted in this group and an old
group contains either $(R\setminus\{a_i\})\cup\{y\}$ or
$(R\setminus\{a_j\})\cup\{y\}$, according as the old face contains
$a_j$ or does not. Both controlling sets have size $r$, so this costs at most $2D$
further overlaps.
Count initial calls only on the unmarked faces of each group and
use the distinct added labels for the marked faces. The resulting
bound $v(L+|P_j|-1)-(r+1)D$ suffices, since
$|P_j|-1\ge(L-1)/r$.
\end{proof}

\begin{lemma}[Local extraction]\label{lem:mark}
Fix $D,M$ and $0<\eta<\eta'$. If \eqref{eq:star} holds with
$\delta\ge\eta'L$, then for large $L$ one can mark at most a fraction
\begin{equation}\label{eq:marks}
                 \frac{\mu}{D}+\frac{rL}{B},\qquad
                 \mu=C|\cW|/N ,
\end{equation}
of all faces so that unmarked faces have degree at most $D$ and every
set of at most $M$ unmarked points at any core satisfies
$|I_A(U)|\ge\eta|U|$. No calls are deleted.
\end{lemma}
\begin{proof}
Mark faces of degree greater than $D$. At each core choose a maximal
disjoint family of nonempty violating sets of size at most $M$
among the remaining points. If they cover at least $L$ points, take
whole sets and, if necessary, a final partial set of size $j<M$ to
reach exactly $L$. The union of their neighborhoods has size at most
$\eta(L-j)+Dj<\eta'L$ for large $L$. This contradicts \eqref{eq:star}.
Mark all the points in the chosen families. Maximality proves the
claim, using $B\binom nk=rN$ for the count.
\end{proof}

\section{Two finite linear programs}\label{sec:program}

Fix $u=p/h>0$ in lowest terms. Give every call $h$ units of capacity
\emph{separately at each core}. We seek $p$ units per external point
when only a small set of points requests service. The units reserved
for individual points will be denoted by $a$. The remaining capacity
$c$ can be assigned to one point chosen after seeing the set. On a tree rooted at a point, send this slack to the point immediately
above each call. Each nonroot point then misses only the slack of the
call immediately above it. To allow any choice of root we subtract
the largest incident slack at each point. Figure~\ref{fig:rules}
shows the two views of this allocation.

\subsection{Windows, faces and slots}

\lead{A window pattern}
On the labeled window $[b]$, at every core $A$ choose integers
$a_{A,R}\ge0$ for its $s$ incident faces $R$ and define
\[
             c_A=h-\sum_{R\supset A}a_{A,R}.
\]
The minus program requires $c_A\ge0$. The plus program requires
$c_A\ge1$ and designates one of the $s$ faces as the parent at $A$.
Use $\sigma_{A,R}=1$ for that face and zero otherwise. All bits
are zero in the minus program.

A face has $r$ cores, naturally indexed by the point omitted.
A call containing that face contributes one \emph{slot}, an array
of $r$ letters $(a_{A,R},c_A,\sigma_{A,R})$ indexed by its cores.
The \emph{type} of a slot is its orbit under permutations of these
$r$ positions. Thus a window pattern $\pi$ supplies $C$ slots.
Let $n_\omega(\pi)$ count slots of type $\omega$.

\lead{A face pattern}
Take a list $P$ of at least one and at most $r(p+2)$ slots, with
a common ordering of the $r$ positions. Each letter has integer entries
$a,c\ge0$, $a+c\le h$ and a bit $\sigma\in\{0,1\}$. In the minus
program the bit is zero. In the plus program $c\ge1$.
In each position, writing $e$ for the slot index, require
\begin{equation}\label{eq:face}
      b_x:=\sum_e(a_e+c_e)-p\ \ge\ \max_e c_e .
\end{equation}
Here $x$ denotes the external point in the link at that position.
An incidence is \emph{tight} if $b_x=c_e$. In the plus program require
also
\begin{equation}\label{eq:flag}
        \#\{e:b_x=c_e,\ \sigma_e=0\}\le1
             \qquad\text{at each position}.
\end{equation}
Each pattern is tested before forgetting the ordering of the positions.
Let $n_\omega(P)$ count its slots of type $\omega$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \shift/\lab in {0/{A call at a core},6.5/{A face at one core}}{
\begin{scope}[shift={(\shift,0)}]
\node[deep] at (1.9,1.7) {\lab};
\foreach \x in {0,1.9,3.8} \draw[thick,deep!80] (1.9,1)--(\x,0);
\end{scope}}
\node[rectangle,fill=deep,text=white,inner sep=3pt] at (1.9,1) {$e$};
\foreach \x/\lab in {0/x,1.9/y,3.8/z}
\node[circle,draw=accent,fill=white,inner sep=2pt] at (\x,0){$\lab$};
\node[accent] at (1.9,-.58) {$a_{xe}+a_{ye}+a_{ze}+c_e=h$};
\node[circle,fill=accent,text=white,inner sep=3pt] at (8.4,1){$x$};
\foreach \x/\lab in {6.5/1,8.4/2,10.3/3}
\node[rectangle,draw=deep,fill=white,inner sep=2pt] at (\x,0){$e_{\lab}$};
\node[accent] at (8.4,-.58) {$\sum_e(a_{xe}+c_e)-\max_e c_e\ge p$};
\end{tikzpicture}
\caption{The same incidences viewed from the two sides of a link.
On a tree each call can pass its slack to its parent point.
A point then misses at most one incident slack.}\label{fig:rules}
\end{figure}

\lead{The programs}
Use one variable $w_\pi$ per window pattern (calls per face)
and $z_P$ per face pattern (fraction of faces). For either sign set
\begin{equation}\label{eq:lp}
\begin{aligned}
 P^\pm(u)=\min\quad & C\sum_\pi w_\pi\\
 \text{subject to}\quad & w_\pi,z_P\ge0,\qquad \sum_P z_P=1,\\
 &\sum_\pi w_\pi n_\omega(\pi)\ge
         \sum_P z_P n_\omega(P) \quad\text{for every type }\omega .
\end{aligned}
\end{equation}
The sign selects the two sets of allowed patterns. Averaging over
coordinate permutations is implicit only in matching types.
At a face we keep the joint constraints across its slots. For example,
in the plus program with $p=2,h=1$, every letter has $a=0,c=1$.
A face with three slots must be the designated parent at least twice
at each core. Being a parent twice on average across cores would not
suffice.

Both programs are feasible. Use $a=0,c=h$ everywhere, any allowed
bits, and $\lceil u\rceil+2$ slots per face, with the type distribution
of a uniform face in this window. The inequalities in \eqref{eq:face}
are then strict. The objectives can thus be bounded a priori, making
the relevant feasible sets compact. The optima are rational and
$P^-(u)\le P^+(u)$ by forgetting the bits.

\subsection{Why the finite cutoff suffices}

Appending a slot preserves the local rules, even beyond the length cutoff. In \eqref{eq:face}
the sum increases by at least the new slack. In the plus program
$b_x$ was already positive, so the new incidence is loose, and no
old loose incidence becomes tight. Conversely, at each position
retain any $p+2$ slots with $a+c>0$, or all such slots if fewer
exist. Take the union over positions. At a position where $p+2$
positive terms were retained, dropping any one slack still leaves
at least $p+1$ units. At the other positions the sum is unchanged.
Thus a feasible list can be shortened to the stated cutoff, with
any unused supply left on the window side of \eqref{eq:lp}.

For example, in the plus program at an integer $t$, $p=t,h=1$,
so $c=1$ and $a=0$. A face needs at least $t+1$ calls. At degree
$t+1$ every incidence is tight, and at larger degrees none is tight.
Only the faces at minimum degree constrain the choice of parents.

\section{Extracting allocations from arbitrary lists}\label{sec:extract}

\begin{proposition}\label{prop:lower}
Under \eqref{eq:scale}, for each positive rational $u$,
\begin{align}
 \liminf \delta/L\ge u&\quad\Longrightarrow\quad
                   \liminf\mumin(\delta)\ge P^-(u),\label{eq:lower1}\\
 \liminf \delta/L>u&\quad\Longrightarrow\quad
                   \liminf\mumin(\delta)\ge P^+(u).\label{eq:lower2}
\end{align}
\end{proposition}

We prove the two statements together. Work on a subsequence attaining
a finite lower limit, and take optimal lists of normalized cost $\mu$.
Fix a degree cutoff $D$ and a round count $T$. All neighborhood tests
below involve at most a constant $M$ points, fixed before $n$ tends
to infinity.

For \eqref{eq:lower1} apply Lemma~\ref{lem:mark} with
$0<\eta<\eta'<u$ and $u-\eta<1/(hM)$. Integrality gives
$h|I_A(U)|\ge p|U|$ for every unmarked $U$ of size at most $M$.
For \eqref{eq:lower2} choose $d>0$ such that
$(p+d)/h<\liminf\delta/L$. The lemma with $\eta=(p+d)/h$ and
a slightly larger $\eta'$ gives the stronger bound
$h|I_A(U)|\ge(p+d)|U|$ on the same range. In each link retain
only the unmarked points but keep all their incident calls.
All omitted point incidences are assigned zero throughout.

\subsection{Messages on an unfolded tree}

Write $e\sim x$ for adjacency in a link. At demand $v=p$ or, when
applicable, $v=p+d$, start with $a^{0}_{xe}(v)=0$ and iterate
\begin{equation}\label{eq:update}
 a^{j+1}_{xe}(v)=
 \left[v-\sum_{\substack{f\sim x\\f\ne e}}
       \left(h-\sum_{\substack{y\sim f\\y\ne x}} a^j_{yf}(v)\right)\right]_+ .
\end{equation}
This is the amount that $x$ still needs from $e$ if all other calls give
it their remaining capacity. The update is monotone in all incoming
values, so the messages are nondecreasing in the round number.

\begin{lemma}\label{lem:tree}
For any fixed number $R$ of rounds, if
$M\ge s\sum_{i=0}^{R-1}(Ds)^i$ and $h|I_A(U)|\ge v|U|$ holds
on the tested sets, then
$\sum_{x\sim e}a^j_{xe}(v)\le h$ for every call and $0\le j\le R$.
\end{lemma}
\begin{proof}
Unfold the graph from a call $e$ into a tree with $j$ layers of
points. Each copy has as children copies of all its neighbors
other than its parent. Stop at calls, so even the last layer
of points has every incident call represented. Repetitions of
base vertices are allowed even on a single branch. Only immediate
backtracking is forbidden. The number of
point copies is at most $M$.

For any selection of point copies, let $m_x$ count those projecting
to $x$ and put $U_i=\{x:m_x\ge i\}$. Above a given base call $f$
there are at least $\max_{x\sim f}m_x$ neighboring call copies,
with the empty maximum zero. Indeed, each selected copy of $x$ sees
one copy of $f$ and no copy of $f$ sees two copies of $x$.
Hence the selection has at least
\[
             \sum_{i\ge1}|I_A(U_i)|
               \ge (v/h)\sum_x m_x
\]
neighbors. The capacitated Hall condition now gives an allocation
of $v$ units to each point copy from calls of capacity $h$.
Explicitly, join a source to points with capacities $v$, join points
to incident calls with unlimited capacity, and join calls to a sink
with capacities $h$. The inequality just proved bounds every cut
below by the total demand.

Starting from the last layer, each point must draw at least its
message from its parent call, by \eqref{eq:update}. At the root
the sum of the messages is therefore at most $h$.
\end{proof}

\subsection{A common round and the tight incidences}

Take $R=T$ in the minus case. In the plus case fix an integer
$K\ge2$ with $K>h/d$ and take $R=T+K+1$. Choose $M$ as in Lemma~\ref{lem:tree}.
For demand $p$ the messages are integers. Summed over every
incidence in every link, their total increase through round $T$
is at most $h\binom bk|\cW|$. Choose a common $j<T$ at which at
most $h\binom bk|\cW|/T$ incidences change in the next update.
Exclude from the face count every face with a change in any of its
positions. Keep \emph{all} messages at round $j$ on the window
side, including those of the newly excluded faces.

Write $a_{xe}=a^j_{xe}(p)$ and $c_e=h-\sum_{x\sim e}a_{xe}$
at each core. On a surviving point the update is stationary for
this step. For every incident call $e$ it gives
\[
             a_{xe}+\sum_{f\sim x,\ f\ne e}(c_f+a_{xf})\ge p .
\]
The singleton test in the original unmarked link ensures that every
surviving point still has an incident call. Taking the
least left side gives precisely \eqref{eq:face}.

For the plus case put $A^i_{xe}=a^i_{xe}(p+d)$. Whenever
$a^i_{xe}(p)>0$, monotonicity and \eqref{eq:update} give
$A^i_{xe}\ge a^i_{xe}(p)+d$. By Lemma~\ref{lem:tree} no call
can have $\sum_x a_{xe}=h$, so every integer $c_e$ is positive.
This argument includes incidences subsequently excluded from
the face count.

In a link draw only the tight incidences of surviving points.
For $i\ge j$ write $\Delta^i_{xe}=A^i_{xe}-a_{xe}\ge0$.
On each drawn incidence the preceding inequality for $e$ is
an equality. Subtraction in \eqref{eq:update} gives
\begin{equation}\label{eq:extra}
 \Delta^{i+1}_{xe}\ge d+
   \sum_{\substack{f\sim x\\f\ne e}}
   \sum_{\substack{y\sim f\\y\ne x}}\Delta^i_{yf}
                     \qquad(j\le i<R).
\end{equation}
Only the first update at demand $p$ has to be stationary on these
incidences. For the later rounds the reference values $a_{xe}$ remain
frozen. All omitted terms on the right are nonnegative, so we may
restrict the sum to the drawn graph. A cycle would allow
$K$ consecutive substitutions around it, forcing a single
increment at least $Kd>h$. In a tree rooted at a call, sum
\eqref{eq:extra} toward the root for $K$ rounds. The sum of the
increments at the root is at least $d$ times the number of points
in the first $K$ point layers, by induction from the leaves of
the truncated tree. If the tree has at least $K$ points, these
layers contain at least $K$ points, again impossible.

Thus the tight graph is a forest with fewer than $K$ points
per component. Root each nontrivial tree at a point. Every call
designates the point toward the root as its parent, and calls
without tight incidences may designate any incident face in the
full window. Each point has at most one tight call for which it
is not the parent. This proves \eqref{eq:flag}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:lower}]
A changed incidence belongs to a single face. Thus the excluded
fraction, including the initial marks, is at most
\[
              \mu/D+rL/B+\frac{hr\mu}{sT},
\]
using $\binom bk=rC/s$. Take $D,T$ sufficiently large and write
$N'$ for the number of surviving faces. Trim their slots as in
Section~\ref{sec:program}. Divide the window counts and the
surviving face counts by $N'$. Each retained slot has its original
supplier, so \eqref{eq:lp} is feasible with value $\mu N/N'$.
First take the limit along the subsequence at fixed $D,T$, then
let both cutoffs grow. This proves the two lower bounds.
\end{proof}

\section{Realizing the local patterns}\label{sec:real}

We now turn the linear programs into lists. A difficulty is that
all $C$ slots served by a call must be compatible on the same
$b$ coordinates. We first balance their marginal distributions
and then choose whole calls by a matching. A related approach to
sparse designs uses conflict-free hypergraph matchings \cite{conflict}.
Here we enforce the prescribed slot frequencies by thinning and
bound repetitions on every relevant set already in the independent
presample. These bounds survive the final choice of a matching.

\subsection{From inequalities to matching marginals}

Fix an optimal solution of either program, with value $\mu_*$.
Let $s_\omega$ and $d_\omega$ denote the left and right sides of
the supply inequality in \eqref{eq:lp}. Choose a face pattern with
probabilities $z_P$. For each type append a random number of slots
with mean $s_\omega-d_\omega$, using the two adjacent integers
and a fixed representative of that type. These extended patterns
remain feasible. Apply one uniform permutation of the $r$ positions
to the entire pattern, including the added slots. Call the outcome
a profile. The maximum length $D_*$ is finite, and the mean length is
$\sum_\omega s_\omega=\mu_*$. Denote profile probabilities by $\rho_P$,
now allowing $P$ to stand for an extended ordered profile.

Sample a window pattern with probabilities $Cw_\pi/\mu_*$
and permute its $b$ coordinates uniformly. At any fixed face
the probability of seeing a particular ordered slot $v$ of type
$\omega$ is $s_\omega/(\mu_*|\omega|)$. This follows first from
transitivity on faces, then from the full permutation action of the
face stabilizer on its cores. The expected number of occurrences of
$v$ in a profile is $s_\omega/|\omega|$. Given $v$ in the window,
choose a profile and one matching slot index $(P,i)$ with weights
$\rho_P$ for each occurrence of $v$ at index $i$. The sum of those
weights is exactly the latter expectation. Make the choices
independently given the window pattern. The resulting joint law $Q$
records the profile and chosen index at each face of the window.
If the $i$th slot of a positive-mass profile $P$ has type $\omega$,
then $s_\omega>0$ and the marginal at any specified face $R$ is
\begin{equation}\label{eq:marginal}
 Q_R(P,i)=
 \frac{s_\omega}{\mu_*|\omega|}\,
 \frac{\rho_P|\omega|}{s_\omega}
 =\frac{\rho_P}{\mu_*}.
\end{equation}
Thus the marginal is uniform over indices conditional on the profile.
For every tuple of positive probability fix one witnessing window
pattern. Interpret profiles on actual sets using increasing coordinate
order. The same construction works with any feasible solution.

\subsection{A sparse matching lemma}

\begin{lemma}\label{lem:matching}
Suppose finitely many profiles of bounded positive lengths and a
joint law $Q$ satisfy \eqref{eq:marginal}, where $\mu_*$ is the
mean length. Fix $0<\epsilon<1$. Along \eqref{eq:scale} there are
profile assignments and a list of at most $(\mu_*+o(1))N/C$ calls
such that each call realizes a configuration of positive $Q$-probability
and no slot is used twice. Except on $o(N)$ marked faces, all slots
are used. At each core and for every nonempty set of at most $L$
unmarked points,
\begin{equation}\label{eq:sparse}
                    D_A(U)\le(1+\epsilon)(|U|-1).
\end{equation}
If $L=o(\log n)$ one can instead ensure that every such induced
incidence graph, with all calls touching $U$, is a forest.
\end{lemma}

\begin{proof}
Assign profiles independently to faces. Write
$H=\binom{n-r}{b-r}$ for the number of possible windows on a fixed
face. Choose
\[
 a_n=\min\{\log B,(B/L)^{\epsilon/16}\},\qquad
 \vartheta=\mu_*a_n/H .
\]
For the forest assertion reduce $a_n$ further, if necessary, to at
most $\exp(\sqrt{\log B/L})$. In either case $a_n\to\infty$.

\lead{Selecting compatible windows}
Independently presample every window with probability $K_0\vartheta$,
where the fixed constant $K_0$ dominates
$\sum_{\mathbf i} Q(\mathbf P,\mathbf i)/\prod_R\rho_{P_R}$
on all profile tuples of positive product probability. This sampling
probability tends to zero. On a presampled window with actual profiles
$\mathbf P$, select index tuple $\mathbf i$ with probability
\[
             \frac{Q(\mathbf P,\mathbf i)}{K_0\prod_R\rho_{P_R}},
\]
rejecting the window with the remaining probability. Use independent
randomness across windows. Conditional on the profile $P$ of one face,
a containing window is accepted using its specified slot $i$ with
probability $\vartheta Q_R(P,i)/\rho_P=\vartheta/\mu_*$.
The conditional expected degree of this slot is $a_n$.

Two containing windows intersecting exactly in this face are
conditionally independent since they have no other face in common.
There are $O(n^{2(b-r)-1})$ other pairs, each jointly presampled
with probability $O(\vartheta^2)$. The conditional variance of a
slot degree is therefore $O(a_n+a_n^2/n)$. With probability tending
to one the slot count is $(\mu_*+o(1))N$ and the sum of absolute
degree deviations from $a_n$ is $o(Na_n)$, by bounded profile lengths,
Cauchy--Schwarz and Markov's inequality.

The slots are now vertices and every accepted window is a $C$-edge.
The expected number of pairs of presampled windows sharing at least
$r+1$ coordinates is
$O(n^{2b-r-1}\vartheta^2)=O(n^{r-1}a_n^2)=o(Na_n)$.
Delete all such conflicts and then trim degrees to $\lceil a_n\rceil$.
With probability tending to one these operations delete $o(Na_n)$
edges in total. The remaining hypergraph is linear, meaning that
two edges share at most one slot. Its degree sum is
$(\mu_*+o(1))Na_n$. Its maximum degree is
between the average $(1+o(1))a_n$ and $\lceil a_n\rceil$, so tends
to infinity. The hypergraph edge-coloring theorem \cite{ps}, in the
maximum-degree form of \cite[Theorem~3.1]{gcs} for fixed uniformity,
partitions it into at most $(1+o(1))\lceil a_n\rceil$ matchings. A largest one contains
$(\mu_*+o(1))N/C$ calls. Marking faces with any unused slot
costs $o(N)$ marks.

\lead{Controlling local repetitions}
It suffices to bound losses in the independent presample.
At a fixed core, for $|U|=x\le L$ there are at most
$x^jB^{s-j}$ possible windows with exactly $j$ external points
in $U$. Each is presampled with probability $O(a_n/B^{s-1})$.
For $z=B/(a_nx)>1$ and presample loss $D^{\rm sam}_A(U)$,
independence and $1+y\le e^y$ give
\[
 \E z^{D^{\rm sam}_A(U)}
  \le \exp\left(O(1)\sum_{j=2}^s
     \frac{a_n x^j B^{s-j}}{B^{s-1}}z^{j-1}\right)
  \le K_1^x .
\]
Consequently a loss of at least $l$ has probability at most
$K_1^x(a_nx/B)^l$. Put $l=\lfloor(1+\epsilon)(x-1)\rfloor+1$.
For all sufficiently large fixed $x_0$ and $x\ge x_0$,
$l\ge(1+\epsilon/2)x$. Multiplication by $\binom Bx$ and the
bound $a_n\le(B/x)^{\epsilon/16}$ give at most
$K_2^x(x/B)^{\epsilon x/4}$ expected violations of size $x$ per core.
For $x\le\sqrt B$ sum a geometric bound with ratio $K_2 B^{-\epsilon/8}$.
Above $\sqrt B$ use ratio $K_2(L/B)^{\epsilon/4}=o(1)$.
Taking $x_0>8(k+1)/\epsilon$ also, the sum over all cores is $o(1)$.
For $2\le x<x_0$, we have $l\ge x$, so there are
$O((\log B)^{x_0})$ expected violations per core. Mark all their
points. Summing over cores gives expected mark count
$O(B^k(\log B)^{x_0})=o(N)$, which suffices by Markov's inequality.
Singletons have zero loss.

\lead{The shorter scale}
For the forest version, an alternating simple cycle using $j$
distinct external points and $j$ distinct calls can be specified by
the ordered points and a window containing each consecutive pair
and the core. At a fixed core its expected count is at most
\[
 B^j\left(B^{s-2}\,O(a_n/B^{s-1})\right)^j\le(K_3a_n)^j .
\]
Summing over $2\le j\le L$ gives $B^{o(1)}$, since
$L\log(K_3a_n)=o(\log B)$. Marking one point of each such cycle
at every core adds $o(N)$ marks with probability tending to one.
All presample properties survive taking a sublist. This proves the lemma.
\end{proof}

\section{Transferring the programs to cost limits}\label{sec:transfer}

\subsection{Expansion from a spanning forest}

Use the list in Lemma~\ref{lem:matching}. At a fixed core take
$1\le |U|\le L$ unmarked points with all incident query labels and
the incidences between them. For each call $e$ write $j_e$ for its
degree in this graph. Because the assigned units at omitted points
are nonnegative,
\begin{equation}\label{eq:resource}
 h|I_A(U)|-p|U|
   \ \ge\ \sum_{x\in U}b_x-\sum_{e\in I_A(U)}(j_e-1)c_e .
\end{equation}
Indeed, $\sum_{x\in U:x\sim e}(a_{xe}+c_e)\le h+(j_e-1)c_e$.
Choose a spanning tree in each component and root it at a point.
A component with $v$ points has
$D_A(V)-v+1\le\epsilon(v-1)$ edges outside its tree, where $V$
is its point set. Each such incidence accounts for at most $h$
units in the last sum. In the trees each nonroot point has one
parent call $e(x)$, and each call has one parent point.
Writing $T$ for the spanning forest, we therefore have
\[
  \sum_e (j_e-1)c_e
  =\sum_{x\text{ nonroot}}c_{e(x)}
    +\sum_{(x,e)\text{ outside }T} c_e .
\]
Define
\[
   g_x=\begin{cases}
          b_x,&x\text{ a root},\\
          b_x-c_{e(x)},&\text{otherwise},
       \end{cases}
 \qquad\text{so that}\qquad
 h|I_A(U)|-p|U|\ge \sum_{x\in U}g_x-h\epsilon|U|.
\]
These tree parents are chosen for the estimate and need not coincide
with the parent bits. By \eqref{eq:face}, $g_x$ is a nonnegative
integer. In the forest version the error term is zero.

For the minus program this already yields
\begin{align}
 \limsup\delta/L<u&\quad\Longrightarrow\quad
     \limsup\mumin(\delta)\le P^-(u),\label{eq:minusup}\\
 L=o(\log n)&\quad\Longrightarrow\quad
     \limsup\mumin(\lceil uL\rceil)\le P^-(u).\label{eq:short}
\end{align}
For \eqref{eq:minusup} choose $\epsilon$ with
$\limsup\delta/L<u-\epsilon$. Apply Lemma~\ref{lem:complete} with
$v=u-\epsilon$, or with $v=u$ in \eqref{eq:short}. The maximum
initial degree is bounded by $D_*$, and repairs cost $o(N)$ calls.

\subsection{Positive slack from the plus program}

At each core retain the tight incidences of unmarked points in the
whole initial list. Every component is a pseudoforest component,
that is, a tree or a graph with one cycle. In fact, each incidence
with bit one can be charged to its call and each with bit zero to
its point. Neither vertex is charged twice, by the window rule and
\eqref{eq:flag}. Thus edges never outnumber vertices in a component.

\begin{lemma}\label{lem:cut}
Fix an integer $K\ge1$ and take $\epsilon<1/K$. With at most
$r(s+1)N/K$ additional marks, every tight component at every core
can be made a tree on at most $K$ point vertices. All initial calls
are retained.
\end{lemma}
\begin{proof}
A cycle on $x\le K$ points gives loss at least $x$, contrary to
\eqref{eq:sparse} since eventually $L\ge K$. Mark one point on
each cycle, at most $B/K$ marks at a core.
Root each remaining nontrivial tree at a point. In a tree with
more than $K$ points take a deepest vertex whose subtree has more
than $K$ points. Each child subtree has at most $K$. If the vertex
is a point, mark it. If it is a call, mark its point children,
at most $s$ of them. The detached components below the cut all
have at most $K$ points. Continue above the cut, keeping a selected
call as a leaf when necessary. Each step settles more than $K$
points at cost at most $s$ marks, giving at most $sB/K$ further
marks per core. Take the union over cores. Removing more points
can only split tight components because the original slots and
their values are kept fixed.
\end{proof}

Use the same spanning-tree estimate on the still unmarked points.
Here $b_x\ge1$, so the root of each tree contributes at least one.
Let $\Delta=D_*(s-1)$, a bound on the number of point children of
a point when intermediate calls are suppressed. We claim that
\begin{equation}\label{eq:positive}
      \#\{x:g_x\ge1\}\ge |U|/Q_K,\qquad Q_K=(1+\Delta K)^h.
\end{equation}
Assign each zero-contribution point to its nearest ancestor with
positive contribution. For a zero-contribution child $x$ of a
point $y$ through $e$,
\[
                        1\le b_x=c_e\le b_y .
\]
Equality $b_x=b_y$ makes both incidences tight. Within the zero
descendants assigned to one ancestor, merge adjacent points of
equal $b_x$. Every merged part is in a tight component and hence
has size at most $K$. This uses the tight graph defined before
taking a spanning tree. The original letters do not change when
a neighboring point is marked. Between successive parts the positive integer
$b_x$ strictly decreases, starting at most at $h$. There are at
most $\Delta$ first parts and at most $\Delta K$ children per part.
Including the ancestor gives at most
$1+\sum_{i=1}^h(\Delta K)^i\le Q_K$ points, proving \eqref{eq:positive}.

Fix $K$ before choosing $\epsilon<\min\{1/K,1/(2hQ_K)\}$.
The unmarked expansion is at least $u+1/(2hQ_K)$. Completion with
this value and the two mark counts yield
\begin{equation}\label{eq:plusup}
 \limsup\mumin(\delta)\le P^+(u)+\frac{C(\lceil u\rceil+1)r(s+1)}K
 \quad\text{if}\quad \limsup\delta/L\le u+\frac{1}{4hQ_K}.
\end{equation}
Here $K$ is fixed throughout the limit in $n$, and the maximum profile
length $D_*$ was fixed from one optimal solution independently of $K$. In particular, for ratios tending to $u$
we may send $K$ to infinity after the length limit.

\subsection{Identification of the curve}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For rational $u<v$, applying \eqref{eq:lower2} and
\eqref{eq:minusup} at an intermediate ratio gives
$P^+(u)\le P^-(v)$. Together with $P^-(u)\le P^+(u)$, this
interlaces both programs on the rationals. Define
\begin{equation}\label{eq:curve}
  \Phi(\lambda)=\inf_{v\in\Q,\ v>\lambda}P^-(v).
\end{equation}
This is nondecreasing and right-continuous. Its left value equals
$\sup_{u\in\Q,\ 0<u<\lambda}P^+(u)$. Indeed, $P^+(u)\le\Phi(u)$,
and for $x<\lambda$ one may insert a rational $u$ between them to
get $\Phi(x)\le P^-(u)\le P^+(u)$.
Equations \eqref{eq:lower2} and \eqref{eq:minusup} give
\eqref{eq:main}. At continuity points the limit follows immediately.

For any fixed sequence of $n,L$ in \eqref{eq:scale}, choose continuity
points increasing to $\lambda$. For each such point $v$, use
$\delta=\lceil vL\rceil$ until switching to the next point. Starting
each stage sufficiently late makes the error from $\Phi(v)$ at
stage $j$ at most $1/j$, by convergence for the fixed ratio.
This gives the lower endpoint. Continuity points decreasing to
$\lambda$ give the upper endpoint. The countability of the jump set
used here follows from monotonicity and local boundedness.

For rational $u$, interlacing gives
$\Phi(u-)\le P^-(u)\le P^+(u)\le\Phi(u)$.
Apply \eqref{eq:lower1} to the sequence attaining the lower endpoint
and \eqref{eq:plusup} to that attaining the upper endpoint, sending
$K\to\infty$. This proves \eqref{eq:both}.
For small $\theta>0$ take
$K=\lfloor c\,\theta^{-1/h}\rfloor$ with a sufficiently small fixed
$c>0$ so that $\theta\le1/(4hQ_K)$. Apply \eqref{eq:plusup} to a
sequence attaining the upper endpoint at $u+\theta$ to obtain
the modulus. Finally \eqref{eq:lower1} and \eqref{eq:short} give
the rounded assertion.
\end{proof}

\begin{corollary}\label{cor:integral}
On each compact interval in $(0,\infty)$, the functions
$\lambda\mapsto\mumin(\lceil\lambda L\rceil)$ converge to $\Phi$
almost everywhere and in $L^1$ along every sequence in \eqref{eq:scale}.
\end{corollary}
\begin{proof}
Use \eqref{eq:main} off the countable jump set and the uniform
bound \eqref{eq:cheap} for dominated convergence.
\end{proof}

\section{Integer ratios and the logarithmic scale}\label{sec:integer}

Fix an integer $t\ge1$ and put $m=t+1$. In the minus program with
$p=t,h=1$, give each letter weight $sa+c$. The weights at a window
core sum to $s$, so the total over the window is $s\binom bk=rC$.
At a face position with some $c=1$, \eqref{eq:face} forces weight
at least $t+1$. When all $c=0$, the weight is at least $st\ge t+1$.
The total weight of a slot depends only on its type. Since the weights
are nonnegative, the supply inequalities give $P^-(t)\ge t+1$. Equality uses $m$
slots with $a=0,c=1$ everywhere.

\subsection{A smaller program for the right value}

Call faces of degree $m$ low. In a window on $[b]$ choose any
family of low faces. At each core incident with low faces, select
one of them as parent. Call the other low incidences children.
Let $a_i(\pi)$ be the number of low faces with $i$ child positions
in this window pattern $\pi$, and $\ell(\pi)=\sum_i a_i(\pi)$.
The allowable face patterns are
\[
 \mathcal V_m=\left\{v\in\mathbb Z_{\ge0}^{r+1}:
       \sum_{i=0}^r v_i=m,\quad\sum_{i=0}^r i v_i\le r\right\}.
\]
Here $v_i$ slots have $i$ child positions. A low face can be a
child at most once at each of its $r$ cores. Conversely, one can
assign disjoint sets of positions of the prescribed sizes to its
$m$ slots. Define
\begin{equation}\label{eq:rootLP}
\begin{aligned}
 A_m=\max\quad &\sum_\pi w_\pi\ell(\pi)\\
 \text{subject to}\quad&
    w_\pi,z_v\ge0,\quad \sum_\pi w_\pi=1,\\
 &\sum_\pi w_\pi a_i(\pi)=\sum_{v\in\mathcal V_m}z_v v_i
                      \qquad(0\le i\le r).
\end{aligned}
\end{equation}
Here the counts are normalized per call. The feasible set is
compact since $m\sum_v z_v=\sum_\pi w_\pi\ell(\pi)$.
Choosing just one low face per call gives $1\le A_m\le C$.
Write $\beta=A_m/C$ and $U_m=m(m+1)/(m+\beta)$.

\begin{lemma}\label{lem:orientation}
Suppose all but $o(N)$ faces have degree at least $m$.
Suppose that after excluding $o(N)$ faces of degree $m$, each
link on the remaining degree-$m$ points and their incident
calls is a pseudoforest. Then $\mu=C|\cW|/N\ge U_m-o(1)$.
\end{lemma}
\begin{proof}
Use just the remaining degree-$m$ faces as low faces. We count
incidences in the full list, even when a call touches only one
remaining low face at a core.
In trees make the point toward a chosen point root the parent
at each call. In each unicyclic component orient the cycle, take
the preceding point as parent at each cycle call, and direct the
branches away from the cycle. Each point is a child at most once.
The counts over all cores divided by $F=|\cW|$ satisfy
\eqref{eq:rootLP}. If the low fraction is $l$, then
\begin{equation}\label{eq:combine}
             mlN\le A_m F,\qquad \mu\ge m+1-l-o(1).
\end{equation}
The first inequality gives $l\le\beta\mu/m$. Substitution into the
second gives the claim.
\end{proof}

\begin{proposition}\label{prop:entry}
We have $\Phi(t)=U_m$. The jump is strict unless $s=m=2$.
\end{proposition}
\begin{proof}
Take an optimum of \eqref{eq:rootLP}. Use window weights
$U_m w_\pi/C$ in the plus program, giving the parent bit to
the chosen low parent at each core and choosing arbitrarily elsewhere.
All letters have $a=0,c=1$. Use face weights $U_m z_v/C$ on
degree-$m$ patterns with the stated disjoint child positions.
These match the low slots exactly by type, since the child count
now determines the type. Their mass is $l=\beta U_m/m$.
The remaining slots have total supply $U_m-ml=(m+1)(1-l)$.
If $l<1$, use mass $1-l$ on patterns of length $m+1$, drawing
each slot according to the normalized remaining type distribution.
They have no tight incidences. This proves $P^+(t)\le U_m$.

For the reverse inequality fix $\theta\in(0,1)$ and take lists
with $\delta/L\to t+\theta$. At each core apply the disjoint-set
argument of Lemma~\ref{lem:mark} only to points of degree at most
$m$. Ignore larger degrees without counting them as exceptions.
Set $a=\lfloor1/\theta\rfloor$ and choose
$1/(a+1)<\theta'<\theta$. This works even if $\theta=1/a$.
Require
expansion $t+\theta'$ for sets of size at most $a+1$.
This excludes fewer than $L$ bounded-degree points per core,
hence $o(N)$ faces globally. Degrees below $m$ are excluded.
A connected set of $a+1$ remaining low points would have loss
at least $a$, exceeding its allowance $(1-\theta')(a+1)$. Indeed, the incident
calls and the $a+1$ points have at least as many incidences as a
spanning tree, and the loss counts incidences minus calls.
Larger components contain such a set, by adjoining adjacent points
successively. Every component on $x\le a$ points has loss at most
$(1-\theta')x<x$ and hence is a tree. Lemma~\ref{lem:orientation}
applies. Taking the lower endpoint at $t+\theta$ and then
$\theta\downarrow0$ gives $\Phi(t)\ge U_m$.

The mean child count per call at an optimum is at least
$rA_m-\binom bk$ and at most $rA_m/m$. Consequently
\begin{equation}\label{eq:beta}
                   \beta\le \frac{m}{s(m-1)}.
\end{equation}
This is strictly below one unless $s=m=2$. In that case all
$C=b$ faces can be low. Order them, choosing the earlier face as
parent at each pair, since every pair shares exactly one core.
The child counts are $0,1,\ldots,r$. For each $i=0,\ldots,r$
give weight $1/2$ to a two-slot pattern with counts $i,r-i$,
adding weights of repeated patterns. This balances all counts,
giving $\beta=1$.
\end{proof}

\subsection{Growth on the right}

The upper estimate $O(\theta)$ follows from Theorem~\ref{thm:main}
with $h=1$. Put $\kappa=(1-\beta)/(mr)$ if $\beta<1$ and $\kappa=1$
otherwise. For $0<\theta<1$ we claim
\begin{equation}\label{eq:slope}
 \Phi((t+\theta)-)\ge
             \frac{m(m+1)}{m+\beta/(1+\kappa\theta)} .
\end{equation}

Use the trees with at most $a=\lfloor1/\theta\rfloor$ points in
the proof of Proposition~\ref{prop:entry}. Write $q_0=mlN/F$
for the mean low count per call. Order all low faces by a single
uniform random permutation and root each tree at its earliest point.
A fixed low face belongs to $r$ trees whose union has at most
$1+r(a-1)\le ra$ low faces. With probability at least $1/(ra)$ it is
a root in all of them. Some ordering therefore puts mass at least
$q_0/(mra)$ on the all-zero child-count pattern in \eqref{eq:rootLP}.

For $\beta<1$, put $\omega=q_0/(Cmra)$. Add window mass $\omega$
on a pattern $\pi_*$ with every face low. For each $i$ add mass
$\omega a_i(\pi_*)$ on the face pattern with one count $i$ and
$m-1$ counts zero. Remove mass $\omega C(m-1)/m$ from the original
all-zero pattern. This is available and cancels the surplus of
zero-count slots exactly. Dividing all variables by $1+\omega$
restores the normalization, so
\[
    q_0+\omega C\le(1+\omega)A_m,\qquad
    q_0\le A_m/(1+(1-\beta)/(mra)).
\]
For $\beta=1$ we have $s=m=2$. Each tree has a root and at most
$a$ points. The mean child count is therefore at most
$(1-1/a)r q_0/2$, and at least $r q_0-rC/2$ by counting cores.
This gives $q_0\le C/(1+1/a)$. In both cases
$q_0\le A_m/(1+\kappa\theta)$. Substitution of
$l=q_0\mu/(Cm)$ into \eqref{eq:combine} proves \eqref{eq:slope}
by attainability of the lower endpoint. The right side has positive
derivative at zero and takes value $U_m$ there.

\subsection{The same positive offset on two scales}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:integer}]
For $L=o(\log n)$ prescribe $m$ identical ordinary slots at each
face and choose indices independently and uniformly in the window
law. Lemma~\ref{lem:matching} supplies the forest version.
On every nonempty unmarked $U$ of size at most $L$ the number
of incident calls is at least $m|U|-(|U|-1)=t|U|+1$.
Lemma~\ref{lem:complete} and \eqref{eq:main} give the first limit.

Now suppose $\log n=o(L)$ and $\delta\ge tL+1$. At each core fewer
than $L$ points have degree below $m$, by \eqref{eq:star}. In the
link restricted to all degree-$m$ points, every set of $L$ points
has loss at most $mL-\delta\le L-1$. With $\delta=tL$ we would
have only the upper bound $L$, which would permit a cycle on $L$
points. We show that $o(B)$ point deletions at
each core suffice to leave a pseudoforest, uniformly over the cores.

Call a component small if it contains fewer than $L$ point vertices.
Small components with at least two independent cycles contain
fewer than $L$ points in total. Otherwise collect whole such
components until the last, truncating that one to a connected set
to reach $L$. A whole component on $x$ points has loss at least
$x+1$, and a connected truncation on $y$ points loses at least
$y-1$. Since at least one whole component is used, this violates
the loss bound. Delete the points of all these small components.

In a large component a cycle of length at most $2L$ could be grown
to a connected set of $L$ points with loss at least $L$. Thus the
girth is at least $2L+2$. A component on $v$ vertices in total
and of average degree $\bar d\ge2$ satisfies
$v\ge2\sum_{i=0}^L(\bar d-1)^i\ge2(\bar d-1)^L$ by the irregular
Moore bound \cite[Theorem~1]{ahl}. Its hypotheses apply to the
bipartite incidence graph. Repeated windows give distinct call
vertices, so no parallel incidence edges occur.
Hence its excess of edges over vertices, if positive, is at most
$v(v^{1/L}-1)/2$. All components together have at most $(m+1)B$
vertices. The sum of positive excesses over the large components
is $o(B)$ since $\log n=o(L)$. Retain a spanning tree and at most
one extra edge per component, marking a point endpoint of each
discarded edge. Removing the marked points leaves a pseudoforest.

Taking the union of the marks over cores excludes $o(N)$ faces.
All calls are kept. Lemma~\ref{lem:orientation} gives the lower
limit $U_m$, and \eqref{eq:main} gives the reverse bound when
$\delta=tL+j$ with $1\le j=o(L)$. This proves \eqref{eq:offset}.
\end{proof}

\section{Explicit values and exact certificates}\label{sec:examples}

\subsection{The first jump for any window size}

Let $H$ be the minimum number of faces of $[b]$ needed to cover its
$k$-sets, and put $\tau=H/C$.
\begin{proposition}\label{prop:first}
Let $d_1=\lceil L/s\rceil$ and $d_2=\lceil 2L/(2s-1)\rceil$.
Under \eqref{eq:scale}, uniformly over the indicated integers,
\begin{equation}\label{eq:twosteps}
 \mumin(\delta)=
 \begin{cases}
    1+o(1),&1\le\delta\le d_1,\\[2pt]
    2/(2-\tau)+o(1),&d_1<\delta\le d_2.
 \end{cases}
\end{equation}
Consequently, for every $s\ge2$,
\[
 \Phi(\lambda)=
 \begin{cases}
      1,&0<\lambda<1/s,\\[2pt]
      2/(2-\tau),&1/s\le\lambda<2/(2s-1).
 \end{cases}
\]
\end{proposition}
\begin{proof}
At each core fewer than $L$ points can have degree zero, so the
mean is at least $1-o(1)$. For the matching upper bound use one
slot per face in Lemma~\ref{lem:matching}. Every call sees at most
$s$ external points, giving expansion $1/s$ on unmarked sets.
Apply Lemma~\ref{lem:complete}.

Now suppose $\delta>d_1$. At a fixed core consider calls whose
$s$ external points all have degree one. Their external sets are
pairwise disjoint. If there were $d_1$ such calls, their union would
contain $L$ points meeting at most $d_1$ calls, contrary to
\eqref{eq:star}. Mark the points of all such calls, fewer than $L$
per core, and the fewer than $L$ points of degree zero. The union
over cores marks fewer than $2rLN/B=o(N)$ faces.

In any window its marked faces and its faces of degree at least
two together cover all cores. Hence at most $C-H$ of its faces
are unmarked and of degree one. Writing $l$ for their fraction
among all $N$ faces, we get
\[
  lN\le(C-H)|\cW|,\qquad
  2-l-o(1)\le\mu,\qquad
  \mu\ge 2/(2-\tau)-o(1).
\]

For sufficiency, choose a minimum cover of the window cores and
permute the window uniformly. Its covering faces are to have
degree two and the others degree one. Set $\mu_*=2/(2-\tau)$.
Give actual faces one or two slots independently with respective
probabilities $\mu_*(1-\tau)$ and $\mu_*\tau/2$.
The target law uses the prescribed degrees and selects a uniform
slot on each face, satisfying \eqref{eq:marginal}. On any unmarked
set of $x$ points containing $y$ degree-two points the call count
is at least
\[
                \max\{(x+y)/s,\ (x-y)/(s-1)\}\ge 2x/(2s-1).
\]
The second term uses the covering condition at the core. The two
bounds meet at $y=x/(2s-1)$. Completion gives distance $d_2$.
The constructions work at the two upper endpoints, and the lower
bounds throughout the respective ranges, proving uniformity.
At an interior ratio of either range, every distance sequence
approaching that ratio eventually belongs to that range. Both
attainable endpoints in Theorem~\ref{thm:main} must therefore equal
the indicated constant. Right continuity gives the value at $1/s$.
\end{proof}

For $k=1$ and $b=3$ one needs two pairs to cover a triple, so
$\tau=2/3$. At distance $\lceil L/2\rceil$ the cost tends to $1$.
At distance $\lceil L/2\rceil+1$ it tends to $3/2$, regardless of
the growth rate in \eqref{eq:scale}. In particular, even when the
ratio tends to a jump point the cost need not vary with the growth
rate if one fixes the rounding rule.

\subsection{A closed formula for two external points}

In this case $C=b=r+1$. Put $j=1+\lfloor2r/m\rfloor$ and
$\xi=2r/m-(j-1)$.
\begin{proposition}\label{prop:two}
For $s=2$ the optimum of \eqref{eq:rootLP} is
\[
                     A_m=\frac{j(j+1)}{j+1-\xi}.
\]
\end{proposition}
\begin{proof}
Each pair of low faces shares a unique core and each such core
contributes one child. Thus a call with $\ell$ low faces contributes
$\binom\ell2$ children. The slot budget gives
$\E[\ell(\ell-1)]\le2r\E[\ell]/m$ under the window law.
The integer inequality $\ell(\ell-1)\ge2j\ell-j(j+1)$ yields the
upper bound $A=j(j+1)/(j+1-\xi)$.

For equality, cut the sequence $1,\ldots,r,1,\ldots,r$ into $m$
consecutive groups, $m\xi$ of length $j$ and the others of length
$j-1$. Empty groups are allowed when $m>2r$. If $m=2$ then
$\xi=0$ and only groups of length $r$ occur. No group repeats a
core, since each length is at most $r$.
Use the groups as slots and choose independently for each core
one of its two occurrences as a child, with equal probabilities.
The child count of a slot of length $d$ has law $\mathrm{Bin}(d,1/2)$.

Use windows with $j$ and $j+1$ low faces in proportions
$A(1-\xi)/j$ and $A\xi/(j+1)$, which sum to one. Omit the second
choice when its mass is zero. For each pair of low faces choose
the child independently by a fair coin. The child count of a low
face in such a window has law $\mathrm{Bin}(\ell-1,1/2)$.
Among low incidences the two window sizes have shares $1-\xi,\xi$,
matching the two group lengths. Scaling the face law by $A/m$
therefore gives every balance equality of \eqref{eq:rootLP}.
\end{proof}

For $k=2,b=4$ and $t=3$, this gives $A_4=12/5$ and
$\Phi(3)=100/23$, whereas $\Phi(3-)=4$. For $k=1,b=3$ and $t=2$
it gives $A_3=9/4$ and $\Phi(2)=16/5$, as in the introduction.

\subsection{A nonintegral jump beyond the first level}\label{sec:cert}

For $k=1,b=3$, the two programs give the following sample values.
All entries can be checked by the rational certificates included
in the source. We detail the check at $5/2$.
\begin{center}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
$u$ & $1/2$ & $2/3$ & $1$ & $4/3$ & $3/2$ & $2$ & $5/2$ & $3$\\
\midrule
$\Phi(u-)$ & $1$ & $3/2$ & $2$ & $27/11$ & $8/3$ & $3$ & $15/4$ & $4$\\
$\Phi(u)$ & $3/2$ & $3/2$ & $2$ & $69/28$ & $8/3$ & $16/5$ & $72/19$ & $30/7$\\
\bottomrule
\end{tabular}
\end{center}

A slot type here is an unordered pair of letters. Name the letters
$A,\ldots,F$ in the orders given below, writing $ac\sigma$ for
the three entries of a letter, each a single digit.
\[
 \begin{array}{c|cccccc}
        &A&B&C&D&E&F\\ \hline
  -&000&010&020&100&110&200\\
  +&010&011&020&021&110&111
 \end{array}
\]
The following lists give primal weights. Each group in parentheses
is a multiset of slot types. For a face, either ordering within each
pair is available. For a window the three slots must be realizable
on its three pairs of coordinates.
\begin{align*}
 w^-:\;&\tfrac34(BC,BC,EE),\quad\tfrac12(CC,CC,CC),\\
 z^-:\;&\tfrac14(EE,EE,EE),\quad\tfrac34(BC,BC,CC,CC),\\
 19w^+:\;&4(AC,AD,FF),\quad 8(AD,BC,EF),\quad12(CC,CD,DD),\\
 19z^+:\;&6(AD,AD,CD,CD),\quad3(CC,CC,CC,CC),\\
         &2(AC,AC,DD,DD),\quad4(BC,BC,DD,DD),\quad4(EF,EF,FF).
\end{align*}
For example, in the minus face $(BC,BC,CC,CC)$ reverse one
of the two $BC$ slots. Each position then has one $B$ and three
$C$ letters, so $1+3\cdot 2-2=5$. In the plus face $(EF,EF,FF)$,
reversing one $EF$ gives one $E$ and two $F$ letters in each
position. The slack is one throughout, and the unique zero bit
at each position belongs to $E$. The slot counts balance, and the
respective costs are $15/4$ and $72/19$.

\lead{Dual certificates}
Give each slot type a nonnegative
price. If each window costs at most $C$ and each legal face costs
at least $v$, then \eqref{eq:lp} gives $P^\pm\ge v$ by summing
the supply inequalities with these prices as multipliers.
In lexicographic order $AA,AB,\ldots,AF,BB,\ldots,FF$ use prices
\begin{align*}
 96\,y^-={}&(0,36,54,36,60,72,72,84,72,90,102,96,86,108,119,72,96,108,120,132,144),\\
 19\,y^+={}&(14,14,16,17,18,18,14,16,17,19,19,18,19,20,20,20,22,21,24,24,24).
\end{align*}

For clarity, the finite verification consists of the following two
enumerations. For each of the three cores of a window enumerate the
ordered pairs of letters with common $c$, assigned units summing to
$2-c$ and bits summing to zero or one according to the sign.
Taking products and collecting the slots yields 44 and 38 different
window multisets. The maximum prices in the displayed integer units
are $288$ and $57$.

For an independent check of the face bounds one can enumerate
only multisets whose price does not exceed the proposed minimum.
Use the $36$ \emph{ordered} pairs of letters, so that $BC$ and $CB$
can play different roles on a face. In the minus case remove the
price-zero pair $AA$. It contributes nothing to either position,
so its deletion preserves feasibility of any legal face. All remaining
prices are at least $36$ or $14$, respectively, so it suffices to
test lists of lengths at most $10$ or $5$. Both are below the
cutoff $14$.

To reproduce the counts, order the allowed pairs lexicographically.
Start with the empty list and budget $V$ in integer units
($360$ or $72$). In every
nonempty list test \eqref{eq:face} at both positions and, for the
plus sign, \eqref{eq:flag}. Append each affordable pair at least as
large as the last one, subtract its price and repeat, allowing
repetitions. Each nonempty multiset occurs once. The table excludes
the empty list and the removable minus pair.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Sign & $V$ & Below $V$ & Legal below $V$ & At $V$ & Legal at $V$\\
\midrule
$-$ & 360 & 232873 & 0 & 39101 & 157\\
$+$ & 72  & 32733  & 0 & 5330  & 88\\
\bottomrule
\end{tabular}
\end{center}
Thus the face minima are $360/96$ and $72/19$. They coincide with
the displayed primal costs, proving a jump of $3/76$ at $5/2$.

\lead{Reproducibility}
The optional Python code following the document checks primal feasibility
and all price bounds with integers and rational numbers. It uses a
shortest-path calculation for the twelve tabulated or supplementary
ratios and repeats the $5/2$ check by the direct enumeration above.
It also compares actual projected subspaces with the partition criterion,
tests the unfolded-tree calculations and checks the small-set and
integer formulas on finite instances. The general limiting arguments
do not depend on these calculations.

\clearpage
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}